\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,microtype}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Additive Conflict Obstructions in Group-Labeled Matroids},pdfauthor={Robert Barritz},pdfsubject={Exact additive realization, conflict graphs and chromatic certificates},pdfkeywords={matroids, abelian group, basis sums, proximity, conflict graph, integer lattice, torsion}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\cB}{\mathcal B}
\newcommand{\p}{\mathbf p}
\newcommand{\kap}{\kappa}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Span}{\operatorname{span}_{\Z}}

\title{Additive Conflict Obstructions in Group-Labeled Matroids}
\author{Robert Barritz}
\date{10 October 2026\quad\textnormal{Preprint 0.2}}
\begin{document}
\maketitle
\begin{abstract}
We study labelings of a finite matroid to an abelian group for which one
basis has a sum different from every other basis. Incidence identities define
a conflict graph whose chromatic number bounds the number of nonroot basis
sums. We give an exact realization criterion using the unsaturated integer
lattice of prescribed class equalities. Two uniform-matroid controls show
why proper graph coloring is not sufficient and why saturation can destroy
valid torsion information. We also describe the entire conflict neighborhood
of a one-element exchange as a cone over a common-minor basis family.
Explicit ternary rank-six and binary rank-eight examples attain the full
rank chromatic bound despite having no SI ordering. The binary example has
a 47-vertex, join-indecomposable, 8-critical induced core with clique number
six, and its full conflict graph contains no $K_5$ joined to an odd cycle.
Finally, the binary six-forbidden proximity theorem yields strict density
and full-value slice conditions for a hypothetical rank-eight obstruction.
These results give obstructions and necessary conditions; they do not prove
the universal five-forbidden or binary seven-forbidden proximity statements.
\end{abstract}

\section{Introduction}
Let $M$ be a finite matroid on $E$, and let $\psi:E\to\Gamma$ label its
elements in an abelian group. Write $\psi(X)=\sum_{e\in X}\psi(e)$.
We use $X-e+f$ for $(X\setminus\{e\})\cup\{f\}$.
The proximity conjecture asks whether, whenever some basis has a sum outside
a finite forbidden set $F$, such a basis can be found within $|F|$ exchanges
of any prescribed basis~\cite{horsch,garamvolgyi}. The published results
include the case $|F|\le4$ for arbitrary matroids~\cite{garamvolgyi}; the
companion paper~\cite{binarysix} treats $|F|\le6$ for binary matroids.

The reduced unique-root problem is useful here. Fix a basis $B$ whose sum
must differ from every other basis sum. The relevant question is how few
values the nonroot bases can collectively have. A source-$B$ SI ordering
produces a clique of size $\rk(M)$ in the conflict graph defined below.
Failure of an SI ordering, however, does not imply failure of the additive
obstruction: a different high-chromatic subgraph may replace that clique.

There are two distinct issues. An incidence identity can forbid two bases
from receiving the same sum; these pairwise restrictions are represented
by a graph. Larger integer combinations of class equalities can still
force the root sum. They are detected by an integer quotient, including
its torsion. Basis lattices already have an established role in exact
matroid labeling~\cite{rieder,horsch}. Our realization criterion is an
elementary application of that quotient viewpoint to a specified partition
of the nonroot basis family; it is not a replacement for the wider literature
on basis lattices.

The paper is organized around these distinctions. Sections~\ref{sec:graph}
and~\ref{sec:lattice} give the graph and quotient formulations.
Section~\ref{sec:cone} proves an exact common-minor neighborhood formula.
Section~\ref{sec:examples} supplies two finite chromatic obstructions.
Section~\ref{sec:binary} gives necessary conditions on a hypothetical binary
rank-eight additive obstruction. The written structural proofs are independent
of the finite example searches; the computational claims in
Section~\ref{sec:examples} have explicit complete domains and compact replay
material.

\section{The original-root conflict graph}\label{sec:graph}
For $X\subseteq E$, let $\p_X\in\Z^E$ be its incidence vector.
Fix $B\in\cB(M)$. All incidence identities below are identities over
$\Z$, even when $M$ is represented over a finite field.

\begin{definition}
The \emph{original-root conflict graph} $G_B(M)$ has vertex set
$\cB(M)\setminus\{B\}$. Distinct $X,Y$ are adjacent if, in one of the two
orientations, there is $Z\in\cB(M)\setminus\{B\}$ such that
\begin{equation}\label{eq:conflict}
 \p_B+\p_X-\p_Y=\p_Z.
\end{equation}
The root is a parameter, not a graph vertex.
\end{definition}

\begin{proposition}\label{prop:bounds}
If $B$ has a unique basis sum under $\psi$, then the nonroot sums properly
color $G_B(M)$. For $r=\rk(M)\ge1$,
\[
 \chi(G_B(M))\le r.
\]
If $E=A\sqcup B$ is a union of complementary bases and $(A,B)$ has a
source-$B$ SI ordering, then $G_B(M)$ contains $K_r$ and hence has chromatic
number $r$.
\end{proposition}
\begin{proof}
Applying $\psi$ to~\eqref{eq:conflict}, the equality $\psi(X)=\psi(Y)$ would
give $\psi(Z)=\psi(B)$, contrary to uniqueness. For the upper bound, color
$X$ by $d_B(X)=|X\setminus B|\in\{1,\ldots,r\}$. A valid oriented identity
implies
\[
 Y\setminus B\subseteq X\setminus B,\qquad B\setminus Y\subseteq B\setminus X.
\]
If the insertion sizes were equal, the first inclusions would be equalities;
the deletion sizes equal the insertion sizes, so the second inclusions would
also be equalities. This would give $X=Y$. Thus each edge joins distinct levels.

An SI ordering is a paired word $((a_1,b_1),\ldots,(a_r,b_r))$ in which every
nonempty interval exchange
$B-\{b_i,\ldots,b_j\}+\{a_i,\ldots,a_j\}$ is a basis.
This is the source-$B$ convention in~\cite{garamvolgyi}.
Put $X_i=B-\{b_1,\ldots,b_i\}+\{a_1,\ldots,a_i\}$ for $1\le i\le r$.
For $i>j$, $\p_B+\p_{X_i}-\p_{X_j}$ is the incidence vector of the
nonroot interval basis on positions $j+1,\ldots,i$. Thus the $r$ prefixes
are pairwise adjacent.
\end{proof}

\begin{definition}
Let $\kap(M,B)$ be the minimum number of distinct nonroot basis sums among
all abelian-group labelings that isolate the root $B$.
\end{definition}
The minimum exists: there is such a labeling, and the number of values is
a nonnegative integer. For rank zero the graph and nonroot family are empty.
For positive rank, labeling elements of $B$ by $0$ and elements outside $B$
by $1$ in $\Z/(r+1)\Z$ shows
\begin{equation}\label{eq:kappa}
 \chi(G_B(M))\le\kap(M,B)\le r.
\end{equation}
This remains true if the actual largest insertion level is smaller than $r$.
For complementary bases, a unique-root labeling with at most $r-1$ nonroot
sums would be a proximity counterexample: taking those values as $F$, the
only avoiding basis $B$ is at distance $r$ from $A$.

\section{Exact additive realization}\label{sec:lattice}
Let $C_1,\ldots,C_q$ partition $\cB(M)\setminus\{B\}$ into nonempty classes.
Choose representatives $R_i\in C_i$ and put
\begin{equation}\label{eq:lattice}
 L=\Span\{\p_X-\p_{R_i}:X\in C_i,\ 1\le i\le q\}\subseteq\Z^E.
\end{equation}
This is the integer subgroup generated by the indicated vectors. It is not
its rational span or its saturation.

\begin{theorem}[Class-lattice criterion]\label{thm:lattice}
There is an abelian-group labeling that is constant on each $C_i$ and keeps
$B$ distinct from every nonroot basis if and only if
\begin{equation}\label{eq:nonmembership}
 \p_B-\p_X\notin L\quad\text{for every }X\ne B.
\end{equation}
One representative per class suffices. When the criterion holds, a finite
abelian group suffices. Different specified classes are permitted to have
the same sum; the conclusion is at most $q$ nonroot values.
\end{theorem}
\begin{proof}
An element labeling extends to a homomorphism $\phi:\Z^E\to\Gamma$.
Class constancy gives $L\subseteq\ker\phi$, so membership of a root
difference would force a root collision. Conversely, use
$Q=\Z^E/L$, labeling each element by the coset of its unit vector.
The class generators give exactly the required equalities, and
\eqref{eq:nonmembership} prevents root collisions. Root differences within
one class have the same coset, which proves the representative assertion.

By the structure theorem for finitely generated abelian groups,
$Q\cong\Z^d\oplus T$ with $T$ finite. Retain the entire torsion summand $T$.
Choose an integer $N\ge2$ larger than the absolute values of every free
coordinate of the finitely many nonzero root differences. In the quotient
$(\Z/N\Z)^d\oplus T$, a nonzero free coordinate survives; a difference
supported only in $T$ also survives. This finite quotient therefore retains
all required separations.
\end{proof}

\begin{corollary}\label{cor:partition}
$\kap(M,B)$ is the smallest number of classes in a partition satisfying
\eqref{eq:nonmembership}. A specified exact-color realization additionally
requires $\p_{R_i}-\p_{R_j}\notin L$ for all $i\ne j$.
\end{corollary}
\begin{proof}
The classes of any root-isolating labeling satisfy the criterion.
Conversely the quotient labeling in Theorem~\ref{thm:lattice} has at most
the specified number of values. Adding the representative differences
gives necessity and sufficiency for distinct class sums. The same finite
quotient argument retains those finitely many extra differences.
\end{proof}

\subsection{A proper coloring that cannot be realized}
Let $M=U_{3,6}$ with complementary bases
$A=\{a_1,a_2,a_3\}$ and $B=\{b_1,b_2,b_3\}$. For $i=1,2,3$, put in $C_i$
the six bases
\[
 \{B-b_j+a_i:1\le j\le3\}\ \cup\ \{A-a_i+b_j:1\le j\le3\},
\]
and put $A$ alone in $C_4$. These classes partition the 19 nonroot bases.
They properly color the full conflict graph. Equal-level vertices are
nonadjacent; between levels one and two in $C_i$, the inserted sets are
$\{a_i\}$ and $A\setminus\{a_i\}$, which are not nested.
But, writing $X_i=B-b_i+a_i$ and $Y_i=A-a_i+b_i$,
\begin{equation}\label{eq:uniformcollision}
 \sum_{i=1}^3(\p_{Y_i}-\p_{X_i})=\p_A-\p_B.
\end{equation}
Class constancy forces $\psi(A)=\psi(B)$. Thus a complete proper coloring
need not isolate the root additively. This does not assert
$\chi(G_B(M))<\kap(M,B)$ for this matroid: both invariants equal three
by~\eqref{eq:kappa} and an SI ordering. It is the specified four-class
coloring that fails realization.

\subsection{Why saturation is invalid}
Take $U_{3,6}$ on $\{0,\ldots,5\}$, root $B=\{1,4,5\}$, and labels
\[
 (\psi(0),\ldots,\psi(5))=(0,1,2,3,4,8)\quad\text{in }(\Z/2\Z)^4,
\]
using bit encodings and XOR addition. The root sum is $13$, attained by
no other basis. Impose the three two-basis classes
$\{014,234\}$, $\{024,134\}$, $\{034,124\}$, and singleton classes on
the remaining 13 bases. Here $014$ means $\{0,1,4\}$, not a decimal mask.
The class lattice has generators
\begin{align*}
 v_1&=(1,1,-1,-1,0,0),\\
 v_2&=(1,-1,1,-1,0,0),\\
 v_3&=(1,-1,-1,1,0,0).
\end{align*}
For $X=\{0,4,5\}$ the root difference $d=(-1,1,0,0,0,0)$ satisfies
$2d=-v_2-v_3$. It lies in the saturation of $L$, but not in $L$:
the first four coordinates of every integer combination of the generators
have equal parity, whereas $d$ has mixed parity. The actual sums $13$ and
$12$ separate $B$ and $X$. Saturation kills precisely relevant order-two
information. There are 13 distinct nonroot sums in this example; it is
not a small-forbidden-set proximity counterexample.

\section{A common-minor cone at a symmetric exchange}\label{sec:cone}
Suppose $b\in B$, $a\notin B$, and $S=B-b+a$ is a basis. Put
\[
 R=B\setminus\{b\},\qquad N_a=(M/a)\setminus b,
 \qquad N_b=(M/b)\setminus a.
\]
Both minors have rank $r-1$ on $E\setminus\{a,b\}$, and $R$ is a basis
of each. Define the full common basis family
$\mathcal C=\cB(N_a)\cap\cB(N_b)$.

\begin{theorem}[Exact neighborhood cone]\label{thm:cone}
The neighbors of $S$ in $G_B(M)$ are exactly
\[
 \{Y\cup\{a\}:Y\in\mathcal C\setminus\{R\}\}.
\]
The induced graph on these neighbors is isomorphic to
$G_R(N_b)[\mathcal C\setminus\{R\}]$. Consequently the graph induced by
$S$ and its neighbors is
\[
 K_1*G_R(N_b)[\mathcal C\setminus\{R\}],
\]
where $*$ denotes graph join.
\end{theorem}
\begin{proof}
$S$ lies in insertion level one. Every edge to a distinct nonroot vertex
$X$ must therefore have the orientation $\p_B+\p_X-\p_S$; the opposite
orientation cannot have larger insertion level than $S$.
The identity is a $0$--$1$ incidence vector exactly when $a\in X$ and
$b\notin X$. Write $X=Y+a$. The residual is $Y+b$.
Thus $X$ and the nonroot residual are bases exactly when $Y$ is a common
basis, excluding $Y=R$, which would give $X=S$ and residual $B$.

For two lifted vertices the identity is
\[
 \p_B+\p_{Y+a}-\p_{Y'+a}
 =\p_{\{b\}}+(\p_R+\p_Y-\p_{Y'}).
\]
The residual is a nonroot basis of $M$ exactly when the term in parentheses
is a nonroot basis of $N_b$. The same reasoning applies to the reverse
orientation. This proves the induced-graph statement, and $S$ is adjacent
to every lifted vertex.
\end{proof}

\begin{remark}
The vertices come from both minors, but the residual edge test is in $N_b$.
It need not be a basis of $N_a$. Nor does the theorem guarantee that the
common-basis induced graph has large chromatic number. Either extra claim
would require a separate hypothesis.
\end{remark}

\section{Full-rank chromatic obstructions without SI}\label{sec:examples}
The examples here use physical element labels $0,1,\ldots,2r-1$ and matrices
$[I_r\mid D]$. The first $r$ labels form $A$, the last $r$ form $B$.
When a subset is written as a decimal mask it means
$\sum_{e\in X}2^e$. Bases are recognized over the displayed field;
conflicts are always computed over $\Z$.

\subsection{A ternary rank-six obstruction}
Over $\F_3$, take
\begin{equation}\label{eq:ternary}
 D=\begin{pmatrix}
 1&0&0&0&1&0\\
 0&1&0&1&1&0\\
 0&0&1&2&0&1\\
 0&1&1&0&0&1\\
 1&0&0&1&2&2\\
 0&1&1&0&1&0
 \end{pmatrix}.
\end{equation}
The following eight bases give a small certificate:
\begin{center}
\begin{tabular}{cl@{\qquad}cl}
\toprule
$v_0$&$\{0,1,2,3,4,5\}$&$v_1$&$\{0,1,2,3,5,9\}$\\
$v_2$&$\{0,1,3,5,9,10\}$&$v_3$&$\{1,3,5,6,9,10\}$\\
$v_4$&$\{0,1,3,7,9,10\}$&$v_5$&$\{1,3,6,7,9,10\}$\\
$v_6$&$\{0,3,7,9,10,11\}$&$v_7$&$\{3,6,7,9,10,11\}$\\
\bottomrule
\end{tabular}
\end{center}
Each entry lists elements, not a mask. The vertices $v_1,v_2,v_7$ form
$K_3$ and are joined to the induced cycle
$v_0,v_3,v_5,v_4,v_6,v_0$. Exactly 23 edges occur.
Since $\chi(K_3*C_5)=6$, Proposition~\ref{prop:bounds} proves
$\chi(G_B(M))=\kap(M,B)=6$.

The finite replay enumerates all $\binom{12}{6}$ subsets, obtains 501 bases,
and exhausts the paired-order search to show that $(A,B)$ has no source-$B$
SI ordering. Thus the chromatic certificate supplies the rank-six additive
obstruction without an SI clique. This example excludes five nonroot sums
for this root in every abelian group. It is not a universal rank-six theorem.

\subsection{A binary rank-eight critical core}
Over $\F_2$, specify the columns of $D$ by their bit masks
\begin{equation}\label{eq:binary}
 (c_0,\ldots,c_7)=(13,38,14,25,81,162,208,224),
 \quad D_{ij}=\lfloor c_j/2^i\rfloor\bmod2,
 \quad 0\le i,j<8.
\end{equation}
The matroid has 4,600 bases, is 3-connected, and the complementary pair
has no source-$B$ SI ordering. Its original-root conflict graph has
4,599 vertices and 165,786 edges.

\begin{theorem}[Finite binary certificate]\label{thm:core}
For the matroid~\eqref{eq:binary},
$\chi(G_B(M))=\kap(M,B)=8$. The 47 bases in Appendix~\ref{app:masks}
induce an 8-critical graph $H$ with 362 edges, clique number six and
connected complement. Moreover, the full $G_B(M)$ contains no subgraph
isomorphic to $K_5*C_{2t+1}$ for any $t\ge1$.
\end{theorem}
\begin{proof}[Computer-assisted proof]
The supplement reconstructs the basis family by modular Gaussian elimination
on all $\binom{16}{8}$ subsets and reconstructs every conflict edge from
the incidence definition. It checks the 47-vertex domain and the complete
362-edge induced graph. The six masks
\[
 64770,56582,53606,37223,36975,4335
\]
form a clique. Precolor them with six distinct colors. A complete recursive
list-coloring search with seven available colors then rejects every
extension. Every seven-coloring could be renamed to have this prescribed
clique coloring, so this is a complete lower-bound test. Insertion levels
give an eight-coloring. Explicit seven-colorings of $H-v$ are checked for
each of its 47 vertices, proving vertex criticality. A complete clique
search gives $\omega(H)=6$, and breadth-first search in the complement
proves join indecomposability.

For the final assertion, the replay enumerates every increasing five-clique
in the full graph and tests its entire common neighborhood for bipartiteness.
All 258,592 such neighborhoods are bipartite. A $K_5*C_{2t+1}$ subgraph
would supply a five-clique with an odd cycle in its common neighborhood,
contrary to this exhaustive test. The graph upper bound and the core lower
bound finish~\eqref{eq:kappa}.
\end{proof}

Here ``8-critical'' means $\chi(H)=8$ and $\chi(H-v)\le7$ for every vertex
$v$. It implies every proper induced subgraph is seven-colorable.
Connected complement means $H$ is not a nontrivial graph join. Neither
statement classifies all critical subgraphs of the full graph or all binary
rank-eight obstruction families. The absence of $K_5*C_{\rm odd}$ in the
full graph is a separate, stronger coverage check, not an inference from
join indecomposability alone.

\subsection{Finite domains and certificate completeness}
The checker uses the following complete finite domains.
\begin{center}
\begin{tabular}{p{0.40\linewidth}p{0.47\linewidth}}
\toprule
Claim & Complete domain or positive certificate\\
\midrule
Basis families & All rank-size subsets; exact field rank\\
Conflict graphs & Every unordered pair of nonroot bases\\
Absence of SI orders & Every paired ordering, pruned only on an already
failed interval\\
Binary 3-connectivity & Every nonempty proper shore; connectivity function\\
Core chromatic lower bound & Every seven-color extension of a fixed $K_6$\\
Core criticality & One explicit seven-coloring for each vertex deletion\\
Clique number & Every increasing clique, with cardinality pruning\\
No $K_5*C_{\rm odd}$ & Every five-clique and its full common neighborhood\\
\bottomrule
\end{tabular}
\end{center}
For SI enumeration, each new token creates exactly the intervals ending
at that token. The search retains the previous suffix-exchange bases and
tests all their extensions, plus the new singleton interval. An invalid
interval can never be repaired by appending later tokens, so pruning loses
no full word. There is no sampling or restriction to one matching.
All executable assertions use explicit exceptions, so optimized Python
does not remove checks. Search limits yield an incomplete result, not a
negative finding. The sealed replay completes these domains; the supplement
records the exact reports and independent implementation boundaries.

\section{Necessary conditions for a binary rank-eight obstruction}\label{sec:binary}
The following results use a lower-rank proximity theorem, not a new
chromatic classification. State that input explicitly:

\medskip\noindent
\textbf{Lower-rank input.} Binary matroids satisfy proximity for at most
six forbidden sums~\cite[Theorem~1.1]{binarysix}.
This input is the published companion candidate preprint, edition 0.7.
Sections 2--5 use their own arguments and examples, apart from standard
background. In this section, strict density, strict support expansion and
the supported-slice conclusions depend on that imported theorem;
Lemma~\ref{lem:sumset} has a proof independent of it.
\medskip

In particular, in a binary rank-$s$ matroid on two complementary bases,
where $1\le s\le7$, a root-isolating labeling has at least $s+1$ total
basis sums. Otherwise its at most $s-1\le6$ nonroot values are a forbidden
set, and the complementary basis is distance $s$ from the only avoiding
basis, contrary to the input theorem.

We first record a classical elementary sumset bound. Its proof is included
to make the use with torsion groups explicit.
\begin{lemma}[Unique representation sumset bound]\label{lem:sumset}
Let $U,V$ be finite nonempty subsets of an abelian group. If some element
of $U+V$ has exactly one representation as $u+v$, then
$|U+V|\ge |U|+|V|-1$.
\end{lemma}
\begin{proof}
Translate the unique representation to $0=0+0$ with $0\in U\cap V$.
Induct on $|V|$, the singleton case being immediate. If $|V|>1$, some
$e\in U$ has $e+V\not\subseteq U$. Otherwise $U+v=U$ for every $v\in V$;
for $v\ne0$ this gives $-v\in U$, contradicting uniqueness of zero.
Put $U_e=U\cup(e+V)$ and $V_e=V\cap(U-e)$. Then $0\in V_e$,
$1\le|V_e|<|V|$, and $|U_e|+|V_e|=|U|+|V|$.
Moreover $U_e+V_e\subseteq U+V$: if $u=e+v$, then
$u+w=(e+w)+v$ and $e+w\in U$.
Zero still has a unique representation. A representation using $u\in U$
is covered by original uniqueness. If $u=e+v$, then
$0=(e+w)+v$ forces $e+w=0$, $v=0$; since also $e\in U$ and $w\in V$,
uniqueness forces $e=w=0$, hence $u=0$.
Induction on $(U_e,V_e)$ proves the bound.
\end{proof}

\begin{theorem}[Strict density]\label{thm:tight}
Let $M$ be a binary rank-eight matroid with $E=A\sqcup B$ complementary
bases. If a labeling isolates $B$ with at most seven nonroot sums, then
\begin{equation}\label{eq:strictdensity}
 |S|<2\rk_M(S)\quad\text{for every nonempty proper }S\subset E.
\end{equation}
\end{theorem}
\begin{proof}
The two bases already give $|S|\le2\rk(S)$. If equality holds for a
nonempty proper $S$, put $s=\rk(S)$. Equality implies that $A\cap S$ and
$B\cap S$ are complementary bases of $M|S$, and their complements are
complementary bases of $M/S$. Also $1\le s\le7$.
Every basis of
$N=(M|S)\oplus(M/S)$, on the same physical ground, is a basis of $M$.
This is a basis subfamily construction; it does not assert that $M$ is
a direct sum. Restrict the actual labeling to the two factors, and let
$U,V$ be their basis-sum sets. Root uniqueness in $M$ makes each factor
root unique and gives a uniquely represented sum $\psi(B)$ in $U+V$.
The lower-rank input gives $|U|\ge s+1$ and $|V|\ge9-s$.
Lemma~\ref{lem:sumset} gives $|U+V|\ge9$, contradicting the at most eight
total basis sums in $M$.
\end{proof}

\begin{corollary}[Strict support expansion]\label{cor:hall}
Under the hypotheses of Theorem~\ref{thm:tight}, normalize a binary
representation as $[I_A\mid D_B]$. For every nonempty proper set $J$ of
$B$-columns, its row support $N_D(J)$ satisfies $|N_D(J)|\ge|J|+1$.
\end{corollary}
\begin{proof}
The columns are independent, so $|N_D(J)|\ge|J|$. If equality holds, the
set consisting of those columns and the identity columns on $N_D(J)$
has rank $|J|$ and size $2|J|$. This is a nonempty proper tight set,
contrary to~\eqref{eq:strictdensity}.
\end{proof}

\begin{theorem}[Every supported slice uses every value]\label{thm:slice}
Under the same hypotheses, suppose $D_{ij}=1$ and let
$N_{ij}=(M/b_j)\setminus a_i$. Then $N_{ij}$ has rank seven and
complementary bases $A\setminus\{a_i\}$ and $B\setminus\{b_j\}$.
Every one of the seven nonroot sum values in $M$ occurs among bases
of $N_{ij}$ lifted by adjoining $b_j$. In particular, there are exactly
seven nonroot values, not fewer.
\end{theorem}
\begin{proof}
$D_{ij}=1$ says $A-a_i+b_j$ is a basis, which proves the stated
complementary bases in the contraction/deletion minor. A basis $X$ of
$N_{ij}$ lifts to $X+b_j$ in $M$; its sum is shifted by the fixed
$\psi(b_j)$. The slice root $B-b_j$ is unique. The lower-rank input
therefore forces at least eight total lifted sums. The ambient graph of
values has at most eight, so the slice uses all eight, including the
root and all seven nonroot values.
\end{proof}

There is an exact partition version. If a partition into at most seven
classes satisfies Theorem~\ref{thm:lattice}, apply its quotient labeling.
Theorem~\ref{thm:slice} forces exactly seven classes with distinct quotient
values; every supported slice meets every class. Since $D$ is nonsingular,
every column and row has a nonzero entry. Consequently the union of bases
in each class contains every element of $B$, and the intersection contains
no element of $A$. These are necessary conditions on a realizable partition.
They do not construct one, and they do not prove its impossibility.

\section{Scope, verification and remaining questions}
The exact additive problem is a partition-lattice problem as well as a
graph-coloring problem. The criterion in Theorem~\ref{thm:lattice} is an
if-and-only-if statement for a specified partition, not an efficient
universal partition enumeration. The common-minor cone does not guarantee
a high-chromatic neighborhood. The two explicit non-SI examples demonstrate
full-rank chromatic mechanisms, but do not establish a universal chromatic
bound for all complementary pairs beyond~\eqref{eq:kappa}.

For an arbitrary rank-six complementary pair, proving
$\kap(M,B)=6$ would exclude a unique-root five-value obstruction at that
rank. For a binary rank-eight pair the analogous target is $\kap(M,B)=8$.
The density and slice theorems restrict a hypothetical binary failure,
but do not settle it. In particular, we prove neither arbitrary-matroid
five-forbidden proximity nor binary seven-forbidden proximity, and no
claim here resolves graphic SIBO.

\paragraph{Computational support.}
The companion ZIP \path{MP03_MATHEMATICAL_SUPPLEMENT_20261010_V2.zip}
contains the exact 47-vertex input, all deletion colorings, standalone
standard-library code, a focused verifier, sealed reports, claim dependencies
and a neutral audit checklist. The finite checker was newly implemented
for this consolidation without importing the earlier mathematical checker
code; it shares the model and historical core certificate. This is a useful
implementation separation, not full independence of discovery, inputs or
AI lineage. A verifier run checks the finite examples and arithmetic
controls, not every written arbitrary-rank proof or the imported proximity
theorem. The dated assurance record distinguishes supplied replays from separately
written adversarial checks and states their limits.

\paragraph{AI assistance and assurance.}
This manuscript consolidates an investigation conducted with substantial
OpenAI and Anthropic AI assistance in proof development, counterexample
search, code, and review. Robert Barritz directed the research and publication;
no personal technical assessment of these proofs by the author is recorded.
Several source results received AI proof audits at their stated scopes.
The consolidated manuscript received a focused external AI proof audit
on 10 October 2026, including separately written finite checks.
It remains a research candidate; no human specialist review or
proof-assistant formalization is recorded. AI agreement and successful computation are
not presented as either. The preparation follows AIM-R v2.4.2~\cite{aimr}.
Literature checking is documented, and comprehensive novelty clearance
is not claimed. Corrections and technical comments may be submitted through
\url{https://tally.so/r/XxVr7O}.

\clearpage
\appendix
\section{The 47-vertex binary core}\label{app:masks}
The root mask is $65280$ and $A$ has mask $255$. The induced core vertex
set is the following, in increasing order. The input JSON supplies the
complete edge list and a seven-coloring after each vertex deletion.
\begin{center}\small
\begin{tabular}{rrrrrr}
\toprule
255&4335&20718&20966&22950&32895\\
33207&34927&34942&35175&36198&36975\\
37175&37223&39015&39030&39267&40230\\
40290&41023&45103&45351&47395&47397\\
47398&47410&48417&48418&48928&53358\\
53606&54598&55335&55342&55650&55714\\
56582&56610&56642&57152&61486&61734\\
62726&63526&63750&63778&64770&\\
\bottomrule
\end{tabular}\end{center}
The insertion-layer upper coloring has class sizes
$(3,8,11,8,8,6,2,1)$. Together with the exhaustive seven-color rejection,
it provides both bounds on $\chi(H)$. Deletion certificates prove criticality
without searching again for each positive coloring.

\end{document}